\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[hmargin=1.2in,vmargin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\title[One family on the edges of a tetrahedron]{One family on the edges\\ of a tetrahedron}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\begin{document}
\begin{abstract}
It is well known that one family of matter, with a right-handed neutrino, is the even part of the exterior algebra of a space $V$ of dimension five. In companion works $V$ is made of the functions with zero sum on the six edges of a tetrahedron, whose vertices are the four kinds of points of the crystal of the $24$-cell. Here we put the two facts together. A set of edges is a graph on four points, and there are $64$ graphs. One family is the space of the even combinations of graphs without boundary. If we forget the boundary we find also the mirror image, and a mass joins each graph with the complementary one. Left and right can be distinguished only if no mode is neutral. Hence the forces of a set of links see the difference between a family and its conjugate if and only if the links connect the four points. The same principle acts on the shortest roads that make a link a force. If the rotations of the tetrahedron respect them, and matter is chiral and without anomalies, then the roads have no arrow and keep the volume, and the group is the one of the Standard Model. These were two assumptions of a companion work. We also find a place for $V$. Around a point of the crystal it is a hypothesis, because only three classes of links leave from there. Around a hole all the six meet with equal rights, and $V$ is geometry. In our action each particle sits in a hole of the crystal of the stations where the forces pass. The honest counterpart is that the exterior algebra is an internal space and not a set of real fermions on the links, that the boundary and the hand are imposed, and that neither the spin nor the number of the families is obtained.
\end{abstract}
\maketitle

\section{Introduction and motivations}
In a small village there are four houses, and between any two of them we can build a road. How many maps of the village are possible? There are six possible roads, and each of them is there or is not, hence the maps are $2^6=64$. A child can draw all of them in an afternoon. \emph{In this work we look for the quarks and the leptons in these drawings.}

The four houses are the four kinds of points of the crystal of the $24$-cell. In \cite{C23} we proved that they are exactly four if neighbours must be different. The roads are the six classes of links, i.e., the edges of a tetrahedron. In \cite{C30} the internal space of matter became a single object, i.e., the space $V$ of the functions on the six links with zero sum, that has dimension five. With an assumption on the links it carries the group of the known forces
\begin{equation}\label{G} G=S(U(3)\times U(2))=\bigl(SU(3)\times SU(2)\times U(1)\bigr)/\ZZ_6 . \end{equation}
On the other hand, it is known from the theory of Georgi and Glashow \cite{GG} that one family is made of the exterior powers of a space of dimension five. Baez and Huerta \cite{BH} explain it with a binary code, i.e., with five questions with answer yes or no.

There is something strange here. The tetrahedron has six edges, and the questions are five. \emph{What happens to the sixth?} It is the constant function. It has no charge, and exactly for this reason it would destroy the difference between left and right. See Table~\ref{tab:syn}.

\begin{table}[ht]\centering\small
\begin{tabular}{lll}\toprule
in the drawings & in physics & where\\\midrule
even graphs without boundary & one family with $\nu^c$ & Thm.~\ref{thm:cyc}\\
the empty graph & $\nu^c$, the right-handed neutrino & Thm.~\ref{thm:hop}\\
complement of a graph & mass, and antiparticle & Thm.~\ref{thm:cyc}\\
no neutral mode & left is different from right & Thm.~\ref{thm:chir}\\
a connected set of links & forces that see this difference & Cor.~\ref{cor:conn}\\
five is larger than three & no gauge anomaly & Thm.~\ref{thm:mom}\\
a road without arrow, with the volume & chirality and no anomaly & Cor.~\ref{cor:road}\\
a link that jumps & hypercharge & Thm.~\ref{thm:hop}\\
four points & the volume can be preserved & Thm.~\ref{thm:four}\\
the six planes through a hole & the space $V$ of a particle & Prop.~\ref{prop:hole}\\\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\emph{Synoptic table. The first column is geometry. The second one needs the assumptions of Sec.~7.}}\label{tab:syn}
\end{table}

\emph{What was known.} Besides \cite{GG,BH}, the spinors of the orthogonal groups as families were studied by Mohapatra and Sakita \cite{MS}, with operators that add and take away modes as in Sec.~2, and by Wilczek and Zee \cite{WZ}. They recall that the orthogonal groups, except $SO(6)$, have no anomalies (see also \cite{GGa}), and that a spinor of a larger group contains the two types of spinors in equal number, as we will see from five to six modes. Clifford algebras with one family inside are in many works, e.g., \cite{St}. Krasnov \cite{Kr} described one family, with the spin included, with the even forms in dimension seven. Forms as fermions are old. Becher and Joos \cite{BJ} put the equation of K\"ahler and Dirac on the lattice, and Banks, Dothan and Horn \cite{BDH} hoped to find there the families.

\emph{What we add.} We did not find in the literature the family as cycles of graphs on four points, the statement on connected links, the choice of the road by matter, the hypercharge as a jump, and the place of $V$ in the crystal. The determinant of Sec.~3 is not new. Our search was not systematic.

\section{Sixty-four graphs}
Let $1,2,3,4$ be four points, and let $l$ be one of the six links between them. We call $l'$ the \emph{opposite} link, i.e., the one without common points with $l$. Let $U=\CC^6$ be the space of the functions on the links, with basis $e_l$, and
\begin{equation}\label{U} U=\CC u\oplus V,\qquad u=\sum_le_l,\qquad V=\{\textstyle\sum f_le_l:\ \sum f_l=0\}=C\oplus W . \end{equation}
Here $C$, of dimension three, contains the functions that change sign when each link is replaced with the opposite one, and $W$, of dimension two, contains the ones that do not change \cite{C30}. The group \eqref{G} acts on $V$ with $C$ for the colour and $W$ for the weak isospin. It acts trivially on $u$ \cite[Sec.~5]{C30}. The hypercharge is $-\frac13$ on $C$ and $\frac12$ on $W$, i.e., $C=(3,1)_{-1/3}$ and $W=(1,2)_{1/2}$.

A \emph{graph} is a set of links. We fix an order of the links, and to the graph $\{l_1<\dots<l_k\}$ we associate the product $e_{l_1}\wedge\dots\wedge e_{l_k}$. The $64$ graphs are then a basis of the exterior algebra $\Lambda U$. The order is only a convention for the signs. We call $a_l^\dagger$ the operator that adds the link $l$, i.e., the product by $e_l$ on the left, and $a_l$ the operator that takes it away with the corresponding sign. They satisfy
\begin{equation}\label{car} a_la_m^\dagger+a_m^\dagger a_l=\delta_{lm},\qquad a_la_m+a_ma_l=0 . \end{equation}
The \emph{boundary} of a graph is the sum, with signs, of the graphs with one link less,
\begin{equation}\label{bd} \partial=\sum_la_l,\qquad\partial^2=0 . \end{equation}
It is the usual boundary of topology, if we imagine the six links as the six vertices of a simplex and the graphs as its faces, where also the empty face is counted. It is not the boundary of the theory of graphs, and a closed path of links is not a cycle in our sense. A combination of graphs is a \emph{cycle} if its boundary is zero. The fields of one family, all left-handed, are $Q=(3,2)_{1/6}$, $u^c=(\bar3,1)_{-2/3}$, $d^c=(\bar3,1)_{1/3}$, $L=(1,2)_{-1/2}$, $e^c=(1,1)_1$ and, if we want it, $\nu^c=(1,1)_0$.

\begin{thm}[a family is made of cycles]\label{thm:cyc}
\textup{(i)} The cycles are the exterior algebra $\Lambda V$. With $0,1,\dots,5$ links they are $1,5,10,10,5,1$.

\textup{(ii)} The $16$ cycles with an even number of links are one family with $\nu^c$, and the $16$ cycles with an odd number of links are its conjugate. No mass term is invariant under $G$ on the family, except the one of $\nu^c$ with itself.

\textup{(iii)} The $32$ even graphs, without the condition on the boundary, are one family and one conjugate family. On them the form
\begin{equation}\label{mass} m(\psi,\phi)=\text{coefficient of the full graph in }\psi\wedge\phi \end{equation}
is an invariant mass term for all the components. It joins each graph with the complementary graph.
\end{thm}
\begin{proof}
(i) The operator $\partial$ is the contraction with the functional $f\mapsto\sum f_l$. It is zero on $V$, and it is a derivation with signs, hence it is zero on $\Lambda V$. Each element of $\Lambda U$ is in one way $\alpha+u\wedge\beta$ with $\alpha,\beta\in\Lambda V$, and $\partial(\alpha+u\wedge\beta)=6\beta$. So it is a cycle if and only if $\beta=0$.

(ii) We have $\Lambda^0V=\nu^c$, then $\Lambda^2V=\Lambda^2C+C\otimes W+\Lambda^2W$, i.e., $u^c+Q+e^c$, because the charges are $-\frac23,\frac16,1$ and $\Lambda^2$ of a triplet is an antitriplet. The volume of $V$ is preserved, hence $\Lambda^{5-k}V$ is the conjugate of $\Lambda^kV$. This gives $\Lambda^4V=\bar C+\bar W=d^c+L$ and the statement on the odd cycles. The six fields are different from their conjugates, and no two of them are conjugate, except $\nu^c$. By the lemma of Schur there is no other invariant bilinear form.

(iii) The even elements are $\alpha+u\wedge\beta$ with $\alpha$ even and $\beta$ odd, and $u$ is invariant. Since forms of even degree commute, $m$ is symmetric, as it is requested for a mass of left-handed fermions with two spin components \cite{C22}. It is invariant because the full graph is, up to a factor, the product of $u$ and of the volume of $V$. On two graphs it is $\pm1$ if one is the complement of the other, and zero otherwise. The complement of an even graph among six links is even, so that no graph remains alone.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round]
\fill[blue!45!cyan,opacity=.10,rounded corners=4pt] (-0.920,-3.02) rectangle (0.920,3.35);\fill[blue!45!cyan,opacity=.10,rounded corners=4pt] (2.940,-3.02) rectangle (4.780,3.35);\fill[blue!45!cyan,opacity=.10,rounded corners=4pt] (6.800,-3.02) rectangle (8.640,3.35);\draw[gray!45,line width=.4pt] (-0.705,-0.290)--(0.705,-0.290);\draw[gray!45,line width=.4pt] (-0.705,-0.290)--(0.150,0.086);\draw[gray!45,line width=.4pt] (-0.705,-0.290)--(0.000,0.931);\draw[gray!45,line width=.4pt] (0.705,-0.290)--(0.150,0.086);\draw[gray!45,line width=.4pt] (0.705,-0.290)--(0.000,0.931);\draw[gray!45,line width=.4pt] (0.150,0.086)--(0.000,0.931);\fill[black!70] (-0.705,-0.290) circle(0.05);\fill[black!70] (0.705,-0.290) circle(0.05);\fill[black!70] (0.150,0.086) circle(0.05);\fill[black!70] (0.000,0.931) circle(0.05);\node[font=\scriptsize,text=gray!60!black] at (0.620,0.750) {$\times1$};\node[font=\small] at (0.000,3.08) {$0$};\node[font=\small,text=blue!70!black] at (0.000,-2.35) {$1$};\draw[red!65!black,line width=1.5pt] (1.225,-0.290)--(2.635,-0.290);\draw[gray!45,line width=.4pt] (1.225,-0.290)--(2.080,0.086);\draw[gray!45,line width=.4pt] (1.225,-0.290)--(1.930,0.931);\draw[gray!45,line width=.4pt] (2.635,-0.290)--(2.080,0.086);\draw[gray!45,line width=.4pt] (2.635,-0.290)--(1.930,0.931);\draw[gray!45,line width=.4pt] (2.080,0.086)--(1.930,0.931);\fill[black!70] (1.225,-0.290) circle(0.05);\fill[black!70] (2.635,-0.290) circle(0.05);\fill[black!70] (2.080,0.086) circle(0.05);\fill[black!70] (1.930,0.931) circle(0.05);\node[font=\scriptsize,text=gray!60!black] at (2.550,0.750) {$\times6$};\node[font=\small] at (1.930,3.08) {$1$};\node[font=\small,text=red!65!black] at (1.930,-2.35) {$5$};\draw[blue!70!black,line width=1.5pt] (3.155,0.560)--(4.565,0.560);\draw[blue!70!black,line width=1.5pt] (3.155,0.560)--(4.010,0.936);\draw[gray!45,line width=.4pt] (3.155,0.560)--(3.860,1.782);\draw[gray!45,line width=.4pt] (4.565,0.560)--(4.010,0.936);\draw[gray!45,line width=.4pt] (4.565,0.560)--(3.860,1.782);\draw[gray!45,line width=.4pt] (4.010,0.936)--(3.860,1.782);\fill[black!70] (3.155,0.560) circle(0.05);\fill[black!70] (4.565,0.560) circle(0.05);\fill[black!70] (4.010,0.936) circle(0.05);\fill[black!70] (3.860,1.782) circle(0.05);\node[font=\scriptsize,text=gray!60!black] at (4.480,1.600) {$\times12$};\draw[blue!70!black,line width=1.5pt] (3.155,-1.140)--(4.565,-1.140);\draw[gray!45,line width=.4pt] (3.155,-1.140)--(4.010,-0.764);\draw[gray!45,line width=.4pt] (3.155,-1.140)--(3.860,0.082);\draw[gray!45,line width=.4pt] (4.565,-1.140)--(4.010,-0.764);\draw[gray!45,line width=.4pt] (4.565,-1.140)--(3.860,0.082);\draw[blue!70!black,line width=1.5pt] (4.010,-0.764)--(3.860,0.082);\fill[black!70] (3.155,-1.140) circle(0.05);\fill[black!70] (4.565,-1.140) circle(0.05);\fill[black!70] (4.010,-0.764) circle(0.05);\fill[black!70] (3.860,0.082) circle(0.05);\node[font=\scriptsize,text=gray!60!black] at (4.480,-0.100) {$\times3$};\node[font=\small] at (3.860,3.08) {$2$};\node[font=\small,text=blue!70!black] at (3.860,-2.35) {$10$};\draw[red!65!black,line width=1.5pt] (5.085,1.409)--(6.495,1.409);\draw[red!65!black,line width=1.5pt] (5.085,1.409)--(5.940,1.785);\draw[red!65!black,line width=1.5pt] (5.085,1.409)--(5.790,2.631);\draw[gray!45,line width=.4pt] (6.495,1.409)--(5.940,1.785);\draw[gray!45,line width=.4pt] (6.495,1.409)--(5.790,2.631);\draw[gray!45,line width=.4pt] (5.940,1.785)--(5.790,2.631);\fill[black!70] (5.085,1.409) circle(0.05);\fill[black!70] (6.495,1.409) circle(0.05);\fill[black!70] (5.940,1.785) circle(0.05);\fill[black!70] (5.790,2.631) circle(0.05);\node[font=\scriptsize,text=gray!60!black] at (6.410,2.450) {$\times4$};\draw[red!65!black,line width=1.5pt] (5.085,-0.290)--(6.495,-0.290);\draw[red!65!black,line width=1.5pt] (5.085,-0.290)--(5.940,0.086);\draw[gray!45,line width=.4pt] (5.085,-0.290)--(5.790,0.931);\draw[red!65!black,line width=1.5pt] (6.495,-0.290)--(5.940,0.086);\draw[gray!45,line width=.4pt] (6.495,-0.290)--(5.790,0.931);\draw[gray!45,line width=.4pt] (5.940,0.086)--(5.790,0.931);\fill[black!70] (5.085,-0.290) circle(0.05);\fill[black!70] (6.495,-0.290) circle(0.05);\fill[black!70] (5.940,0.086) circle(0.05);\fill[black!70] (5.790,0.931) circle(0.05);\node[font=\scriptsize,text=gray!60!black] at (6.410,0.750) {$\times4$};\draw[red!65!black,line width=1.5pt] (5.085,-1.990)--(6.495,-1.990);\draw[red!65!black,line width=1.5pt] (5.085,-1.990)--(5.940,-1.615);\draw[gray!45,line width=.4pt] (5.085,-1.990)--(5.790,-0.768);\draw[gray!45,line width=.4pt] (6.495,-1.990)--(5.940,-1.615);\draw[red!65!black,line width=1.5pt] (6.495,-1.990)--(5.790,-0.768);\draw[gray!45,line width=.4pt] (5.940,-1.615)--(5.790,-0.768);\fill[black!70] (5.085,-1.990) circle(0.05);\fill[black!70] (6.495,-1.990) circle(0.05);\fill[black!70] (5.940,-1.615) circle(0.05);\fill[black!70] (5.790,-0.768) circle(0.05);\node[font=\scriptsize,text=gray!60!black] at (6.410,-0.950) {$\times12$};\node[font=\small] at (5.790,3.08) {$3$};\node[font=\small,text=red!65!black] at (5.790,-2.35) {$10$};\draw[blue!70!black,line width=1.5pt] (7.015,0.560)--(8.425,0.560);\draw[blue!70!black,line width=1.5pt] (7.015,0.560)--(7.870,0.936);\draw[blue!70!black,line width=1.5pt] (7.015,0.560)--(7.720,1.782);\draw[blue!70!black,line width=1.5pt] (8.425,0.560)--(7.870,0.936);\draw[gray!45,line width=.4pt] (8.425,0.560)--(7.720,1.782);\draw[gray!45,line width=.4pt] (7.870,0.936)--(7.720,1.782);\fill[black!70] (7.015,0.560) circle(0.05);\fill[black!70] (8.425,0.560) circle(0.05);\fill[black!70] (7.870,0.936) circle(0.05);\fill[black!70] (7.720,1.782) circle(0.05);\node[font=\scriptsize,text=gray!60!black] at (8.340,1.600) {$\times12$};\draw[blue!70!black,line width=1.5pt] (7.015,-1.140)--(8.425,-1.140);\draw[blue!70!black,line width=1.5pt] (7.015,-1.140)--(7.870,-0.764);\draw[gray!45,line width=.4pt] (7.015,-1.140)--(7.720,0.082);\draw[gray!45,line width=.4pt] (8.425,-1.140)--(7.870,-0.764);\draw[blue!70!black,line width=1.5pt] (8.425,-1.140)--(7.720,0.082);\draw[blue!70!black,line width=1.5pt] (7.870,-0.764)--(7.720,0.082);\fill[black!70] (7.015,-1.140) circle(0.05);\fill[black!70] (8.425,-1.140) circle(0.05);\fill[black!70] (7.870,-0.764) circle(0.05);\fill[black!70] (7.720,0.082) circle(0.05);\node[font=\scriptsize,text=gray!60!black] at (8.340,-0.100) {$\times3$};\node[font=\small] at (7.720,3.08) {$4$};\node[font=\small,text=blue!70!black] at (7.720,-2.35) {$5$};\draw[red!65!black,line width=1.5pt] (8.945,-0.290)--(10.355,-0.290);\draw[red!65!black,line width=1.5pt] (8.945,-0.290)--(9.800,0.086);\draw[red!65!black,line width=1.5pt] (8.945,-0.290)--(9.650,0.931);\draw[red!65!black,line width=1.5pt] (10.355,-0.290)--(9.800,0.086);\draw[red!65!black,line width=1.5pt] (10.355,-0.290)--(9.650,0.931);\draw[gray!45,line width=.4pt] (9.800,0.086)--(9.650,0.931);\fill[black!70] (8.945,-0.290) circle(0.05);\fill[black!70] (10.355,-0.290) circle(0.05);\fill[black!70] (9.800,0.086) circle(0.05);\fill[black!70] (9.650,0.931) circle(0.05);\node[font=\scriptsize,text=gray!60!black] at (10.270,0.750) {$\times6$};\node[font=\small] at (9.650,3.08) {$5$};\node[font=\small,text=red!65!black] at (9.650,-2.35) {$1$};\draw[gray!60!black,line width=1.5pt] (10.875,-0.290)--(12.285,-0.290);\draw[gray!60!black,line width=1.5pt] (10.875,-0.290)--(11.730,0.086);\draw[gray!60!black,line width=1.5pt] (10.875,-0.290)--(11.580,0.931);\draw[gray!60!black,line width=1.5pt] (12.285,-0.290)--(11.730,0.086);\draw[gray!60!black,line width=1.5pt] (12.285,-0.290)--(11.580,0.931);\draw[gray!60!black,line width=1.5pt] (11.730,0.086)--(11.580,0.931);\fill[black!70] (10.875,-0.290) circle(0.05);\fill[black!70] (12.285,-0.290) circle(0.05);\fill[black!70] (11.730,0.086) circle(0.05);\fill[black!70] (11.580,0.931) circle(0.05);\node[font=\scriptsize,text=gray!60!black] at (12.200,0.750) {$\times1$};\node[font=\small] at (11.580,3.08) {$6$};\node[font=\small,text=gray] at (11.580,-2.35) {$0$};\node[font=\small,text=blue!70!black] at (0.000,-2.78) {$\nu^c$};\node[font=\small,text=blue!70!black] at (3.860,-2.78) {$Q,u^c,e^c$};\node[font=\small,text=blue!70!black] at (7.720,-2.78) {$d^c,L$};\node[font=\small,anchor=east] at (-1.0,3.08) {links};\node[font=\small,anchor=east] at (-1.0,-2.35) {cycles};\end{tikzpicture}
\caption{\emph{The $64$ graphs on four points are $11$ up to motions, and the small number says how many graphs there are of each type. Under each column there is the number of independent cycles. The family (blue) is made of the even cycles, and the odd ones (red) are the antiparticles. The complement exchanges the column $k$ with the column $6-k$.}}\label{fig:graphs}
\end{figure}

In simple words, a drawing with an even number of roads has a partner, i.e., the map of the missing roads, and the two together can form a mass. If the boundary is zero the modes are only five, the complement of an even set is odd, the partner is not there, and the family remains light. \emph{Five is odd and none of the five modes is neutral, and these are the reasons why left is not right.}

A cycle is not a single graph, and the dimensions $1+10+5$ are obtained from $1+15+15$ graphs. What does the condition $\partial\psi=0$ really say? By \eqref{car} the operator $\frac16\partial^\dagger\partial$ is the number, $0$ or $1$, of the constant modes. Thus \emph{zero boundary means that the constant mode is empty}. The proof of (i) holds for any space and any functional on it, and the tetrahedron enters only through $V$. The handedness is not explained either. If we ask instead that $\partial^\dagger\psi=0$, i.e., that the constant mode is full, the even graphs give the $16$ combinations $u\wedge\beta$ with $\beta$ odd, and they are the conjugate family. The choice between the two conditions is the choice of the hand.

\section{Chirality is a determinant}
The sixth mode destroys the chirality because it is neutral. We show that this is the only way.

\begin{thm}[no neutral mode]\label{thm:chir}
Let $K$ be a compact connected group of unitary maps with determinant one of a space $V$ of odd dimension $n$, and let $\chi$ be the character of $K$ on $\Lambda^{\rm even}V$. Then
\begin{equation}\label{det} \chi(g)-\overline{\chi(g)}=\det(1-g) . \end{equation}
The representation $\Lambda^{\rm even}V$ is equivalent to its conjugate if and only if zero is a weight of $V$, i.e., one of the $n$ modes is neutral for a maximal torus of $K$.
\end{thm}
\begin{proof}
Let $z_1,\dots,z_n$ be the eigenvalues of $g$. The product $\prod_j(1-z_j)$ is the sum over the sets of modes of the products of the $z_j$, with the sign $+$ for the even sets and $-$ for the odd ones. Since $\prod z_j=1$ and $n$ is odd, the complement sends the even sets to the odd ones and each product to its inverse, i.e., to its conjugate. This is \eqref{det}. Two representations are equivalent if and only if they have the same character, and it is sufficient to look at a maximal torus. There $\det(1-g)$ is a product of $n$ analytic functions $1-e^{iw_j}$, where the $w_j$ are the weights. On a connected torus the product is identically zero only if one of the factors is, i.e., if $w_j=0$ for some $j$.
\end{proof}

The formula \eqref{det} is classical. The difference of the characters of the two half-spin representations of $Spin(2n)$ is, up to the sign, the product of the $z_j^{1/2}-z_j^{-1/2}$ \cite[Lecture~20]{FH}, and when $\prod z_j=1$ this is $\det(1-g)$. We remark that a zero weight is not always a vector fixed by the group. For the rotations $SO(5)$ of a real space of dimension five no vector is fixed, but each rotation has an axis, and $\Lambda^{\rm even}V$ is equivalent to its conjugate. For \eqref{G} the weights of $V$ are not zero and the family is chiral, as it was known. Now we apply the theorem to other groups.

\begin{cor}[connected links]\label{cor:conn}
For a set $S$ of links let $K_S$ be the group generated by the circles of its links, that are defined in \cite[Thm.~5]{C23}. The family and its conjugate are equivalent under $K_S$ if and only if the links of $S$ do not connect the four points. In particular one or two links never see the difference, and three links are enough if they do not form a triangle.
\end{cor}
\begin{proof}
If the links connect the four points, then $K_S=G$ by \cite[Thm.~5]{C23}, and no weight is zero. If they do not, by the same proof there is a vector of $C$ different from zero that is fixed by all the circles. Then $\det(1-g)=0$ on $K_S$, and also on its closure. The characters are equal by \eqref{det}. To connect four points at least three links are necessary.
\end{proof}

We remark that here the graph $S$ is not a state of matter. It says which roads are open for the forces. Of the $64$ sets, $38$ connect the points, and the minimal ones are the $16$ trees. \emph{If the village is divided in two parts, a traveller cannot know if he is made of matter or of antimatter.}

\begin{cor}[switches and dimmers]\label{cor:real}
The $24$ permutations of the four points, and more generally the real orthogonal maps of $V$ with determinant one, do not distinguish the family from its conjugate.
\end{cor}
\begin{proof}
A real orthogonal map with determinant one in odd dimension has the eigenvalue one, and $\det(1-g)=0$. An exchange of two points has determinant one on $V$ \cite[Thm.~3]{C30}, and \eqref{det} holds for each single map.
\end{proof}

In \cite{C23} the same rule gives switches over the real numbers and dimmers over the complex ones. Now we see that the switches are blind to the handedness. The complex numbers are necessary. This will choose the road of a link in Corollary \ref{cor:road}.

\begin{cor}[the Higgs field]\label{cor:higgs}
Let $h\neq0$ be a vector of $W$. Under the subgroup $U(3)$ of $G$ that fixes $h$, i.e., the strong force and electromagnetism, the family is equivalent to its conjugate. Let $c_h$ be the operator that adds $h$ plus the operator that takes it away. Then
\begin{equation}\label{yuk} m_h(\psi,\phi)=\text{coefficient of the volume of $V$ in }\psi^{\tau}\wedge c_h\phi, \end{equation}
where $\tau$ inverts the order of the products, is a mass term for all the $16$ components, invariant under this $U(3)$.
\end{cor}
\begin{proof}
The first statement is Theorem \ref{thm:chir}, because $h$ is a neutral mode. By \eqref{car} $c_h^2=|h|^2$, hence $c_h$ is an isomorphism between even and odd cycles. Let $(\psi,\phi)$ be the coefficient of the volume in $\psi^\tau\wedge\phi$. It is not degenerate, and it pairs even with odd. It is symmetric, because the inversion of the order has the sign $+$ on five factors. Moreover $(c_h\psi,\phi)=(\psi,c_h\phi)$. For the product by $h$ this is clear. For the contraction it follows from the fact that the contraction of $\psi^\tau\wedge\phi$ is zero, when this form has degree six. Then $m_h(\psi,\phi)=(\psi,c_h\phi)=(c_h\psi,\phi)=(\phi,c_h\psi)=m_h(\phi,\psi)$.
\end{proof}

This is the well-known coupling of two spinors and a vector of $SO(10)$, read on the graphs. \emph{The Higgs field adds or takes away a mode, and in this way the partner of each graph appears again.} The part that adds gives mass to the quarks up and to the neutrino, and the part that takes away to the quarks down and to the electron. With the single form \eqref{yuk} all the masses are equal, that is false in nature. The group $G$ allows four independent coefficients.

\section{Why the anomalies cancel}
For a hermitian map $X$ of the modes, with eigenvalues $x_j$, let $\hat X$ be the corresponding charge of the graphs or of the cycles. On a set of modes it is the sum of the $x_j$ of the set. For matter on the even sets, the gauge anomalies in dimension four are the numbers $\mathrm{Tr}\,\hat X^3$, for all the $X$ in the algebra of the group, and the one with gravity is $\mathrm{Tr}\,\hat X$. Also the anomalies with different generators are contained here, because a symmetric cubic form is determined by its values on the diagonal.

\begin{thm}[all the odd sums]\label{thm:mom}
Let $n$ be odd, and $\sum_jx_j=0$. On the even sets of $n$ modes
\begin{equation}\label{sinh} \mathrm{Tr}\,\sinh(t\hat X)=-\tfrac12\prod_{j=1}^n2\sinh\tfrac{tx_j}2 . \end{equation}
Therefore $\mathrm{Tr}\,\hat X^k=0$ for each odd $k<n$, while $\mathrm{Tr}\,\hat X^n=-\frac{n!}2\det X$.
\end{thm}
\begin{proof}
We put $z_j=e^{tx_j}$ in the proof of Theorem \ref{thm:chir}. The complement changes the sign of $\hat X$, so that the difference between even and odd sets is $2\,\mathrm{Tr}\sinh(t\hat X)$. On the other side $1-e^{tx_j}=-e^{tx_j/2}\,2\sinh\frac{tx_j}2$, and the product of the exponentials is one. The product in \eqref{sinh} begins with $t^n\det X$.
\end{proof}

\begin{cor}\label{cor:anom}
Let $K$ be a compact connected group of unitary maps with determinant one of $\CC^n$, and let the matter be on the even sets of the $n$ modes. The matter is chiral, i.e., not equivalent to its conjugate, and free from the local anomalies in dimension four, i.e., $\mathrm{Tr}\,\hat X=\mathrm{Tr}\,\hat X^3=0$ for all the $X$, if and only if $n$ is odd, $n\geq5$, and no mode is neutral.
\end{cor}
\begin{proof}
If $n$ is even, the complement sends even sets to even sets and the matter is equivalent to its conjugate. For $n=1$ the group is trivial. For $n=3$ the anomaly is $-3\det X$. It is zero for every $X$ in the algebra of the torus only if one weight is zero, and then the matter is not chiral. For $n\geq5$ we use the two theorems.
\end{proof}

The hypothesis on the determinant is essential. If $\ell=\mathrm{Tr}\,X$ is not zero, \eqref{sinh} is true only for the shifted charges $\hat X-\frac\ell2$, as in \cite{C22}. If we do not shift them there is an anomaly with gravity, since each mode is in half of the even sets, and $\mathrm{Tr}\,\hat X=2^{n-2}\ell$. The hand is not decided by the corollary, because also the odd sets satisfy it.

So the smallest number of modes is five. With three modes chirality and consistency exclude each other, and with five they live together. \emph{An anomaly is a sum of cubes, and it can feel only three modes at the same time. If the modes are five, the even sets and the odd ones are indistinguishable for it.} For $n\geq5$ there is no global anomaly of the group either, on the space-times with a spin structure. Indeed the matter is the restriction of a representation of $SU(n)$ without local anomalies, and $\Omega_5^{Spin}(BSU(n))=0$ for $n\geq3$, because $Sq^2c_2=c_3$ modulo $2$ (for $n=5$ see \cite{GEM}). In the language of $SO(2n)$ the cancellation is known \cite{GGa,WZ}, and the exception $n=3$ is $SO(6)$.

For the hypercharge, with $x_j=-\frac13$ three times and $\frac12$ twice, the formula \eqref{sinh} is
\begin{equation}\label{Ysinh} \sum_{\text{family}}\sinh(tY)=16\,\sinh^3\frac t6\,\sinh^2\frac t4 . \end{equation}
The numbers $\frac16,-\frac23,\frac13,-\frac12,1$ look accidental, but the product begins with $t^5$, hence $\sum Y=\sum Y^3=0$. The other odd sums are positive, e.g., $\sum Y^5=\frac59$. For the electric charge one factor is $\sinh0$, and all the odd sums vanish.

\subsection*{Matter chooses the road} In \cite{C30} a link becomes a force if we can travel from the identity to its exchange $s_l$ with a road $e^{itA_l}$, $0\leq t\leq\pi$. The shortest roads that respect the tetrahedron were found there under two further assumptions, i.e., the road has no arrow and it keeps the volume. Now we show that matter can replace both of them. The \emph{circle} of a road is the set of all the $e^{itA_l}$ with $t$ real.

\begin{cor}[the road of a chiral family]\label{cor:road}
For each of the six links let $e^{itA_l}$ be a shortest road of unitary maps of $V$ from the identity to $s_l$, for the metric $\mathrm{tr}A^2$. Let $K$ be the closed group generated by the six circles, and let matter have values in $\Lambda^{\rm even}V$, with the action induced by the one on $V$. Suppose that
\begin{itemize}
\item[(a)] each of the $12$ rotations $g$ of the tetrahedron carries the circle of $l$ into the circle of $gl$;
\item[(b)] matter is chiral, i.e., it is not equivalent to its conjugate under $K$;
\item[(c)] the anomaly with gravity vanishes, i.e., $\mathrm{Tr}\,\hat X=0$ for all the $X$ in the algebra of $K$.
\end{itemize}
Then no road has an arrow, all of them preserve the volume, $A_l=\pm H_l$, and $K$ is the group \eqref{G}. Conversely, these roads satisfy \textup{(a)}, \textup{(b)} and \textup{(c)}.
\end{cor}
\begin{proof}
The rotation $d_l=s_ls_{l'}$ keeps the link $l$, hence it preserves its circle, and $d_lA_ld_l=\pm A_l$. The rotations carry each link to any other, and the sign is the same for all.

\emph{Sign $-$, the road has an arrow.} The $12$ rotations carry the arrow of a link to each of the $12$ arrows, in one way only. Thus the signs of the $A_l$ can be chosen so that we are in the case of \cite[Prop.~8]{C30}, and $K$ is $SO(5)$, up to a constant phase between $C$ and $W$. Each of its elements has the eigenvalue one. By Theorem \ref{thm:chir} the family is equivalent to its conjugate, against (b).

\emph{Sign $+$, there is no arrow.} The space reversed by $s_l$ is made of one direction of $C$ and one of $W$, where $d_l$ is $-1$ and $1$. On a shortest road $A_l$ has eigenvalues $\pm1$ on this space and zero elsewhere \cite[Thm.~7]{C30}. It commutes with $d_l$, hence $A_l=\pm(P^W_l\pm P^C_l)$, where $P^C_l$ and $P^W_l$ are the projectors on the two directions. The rotations preserve $C$ and $W$, so that the second sign is the same for all the links. If it is $+$, then $\mathrm{Tr}\,A_l=\pm2$ and $\mathrm{Tr}\,\hat A_l=8\,\mathrm{Tr}\,A_l=\pm16$, against (c). If it is $-$, then $A_l=\pm H_l$, that generate \eqref{G}, and we have the converse by Corollary \ref{cor:anom}.
\end{proof}

What is assumed is then the following. A link can be travelled, by a shortest road for the metric $\mathrm{tr}A^2$. The tetrahedron respects the circles. Matter is in $\Lambda^{\rm even}V$ with the charges of the modes, it is chiral, and it has no anomaly with gravity. The absence of the arrow and the volume are now consequences. The corollary does not say why the roads are the shortest ones, nor why matter is chiral, but this second fact is observed. \emph{A road with an arrow would give a world where left and right are the same.}

\section{The portraits of the particles}
\subsection{A link that jumps} In \cite{C30} the hypercharge is a combination of the exchanges of the points. On the links it has a simpler form.

\begin{thm}[hypercharge as a jump]\label{thm:hop}
\textup{(i)} On the functions on the links
\begin{equation}\label{hop} 6Y\,e_l=2\,e_{l'}-\tfrac12\sum_{m\sim l}e_m , \end{equation}
where $m\sim l$ are the four links that have one point in common with $l$.

\textup{(ii)} In each graph the mean value of the hypercharge is zero, and also the mean value of the generator $H_l$ of the circle of each link.

\textup{(iii)} The only graphs with a definite hypercharge are the empty one and the full one, and both are neutral.
\end{thm}
\begin{proof}
(i) By \cite[Prop.~11]{C30} we have $6Y=D-\frac12E$ on $V$, where $D$ is the sum of the three double exchanges and $E$ of the six exchanges, and on $u$ this is $3-3=0$. One double exchange fixes $l$ and two send it to $l'$, so that $De_l=e_l+2e_{l'}$. The exchanges of the ends of $l$ and of $l'$ fix $l$, and the other four send it to the four links $m\sim l$. Thus $Ee_l=2e_l+\sum_{m\sim l}e_m$.

(ii) The operator on the graphs is $\sum_{l,m}Y_{lm}a_l^\dagger a_m$, and its mean value in a graph is the sum of the $Y_{ll}$ of its links. These are zero by (i). For the link $l$ we have $H_l=\frac12(s_ls_{l'}-s_{l'})$ \cite[Thm.~7]{C30}, where $s_l$ is the exchange. On $l$ and $l'$ it is zero. The other four links are all moved by $s_ls_{l'}$ and by $s_{l'}$, and the diagonal terms are zero.

(iii) If a link of the graph can jump on a free link we obtain a different graph, with a coefficient that is not zero because in \eqref{hop} all the coefficients are different from zero. Hence the graph has no free links, or no links.
\end{proof}

The six links are the vertices of an octahedron, i.e., the middle points of the edges of the tetrahedron, and $m\sim l$ means that they are neighbours there. The hypercharge moves a link to the opposite vertex and to the neighbours (Fig.~\ref{fig:part}, on the right). The sum of the amplitudes is zero, and for this reason the constant function is neutral. \emph{A drawing has no charge. Only a superposition of drawings can have one, and the empty drawing is the right-handed neutrino.}

\subsection{A basis for the solid} Let $l_1,l_2,l_3$ be the links $\{12\},\{13\},\{14\}$. For each of the three pairs of opposite links we set
\begin{equation}\label{cp} c_a=e_{l_a}-e_{l_a'},\qquad p_a=e_{l_a}+e_{l_a'},\qquad a=1,2,3 . \end{equation}
The $c_a$ are a basis of $C$, i.e., \emph{the three colours are the three pairs of opposite edges}, and the combinations of the $p_a$ with zero sum are $W$. We call \emph{angle} a graph made of two links with a common point. There are $12$ of them, three for each point and three for each face. For four links the complement of an angle is a triangle with a tail, and the complement of two opposite links is a quadrilateral. Table \ref{tab:part} contains the portraits, that are obtained by a direct computation.

\begin{table}[ht]\centering\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lllll@{}}\toprule
field & cycle & graphs & $Y$ & for $S_4$\\\midrule
$\nu^c$ & the empty graph & $1$ & $0$ & $1$\\
$u^c$ & $c_a\wedge c_b$ & $4$ angles & $-2/3$ & $C'$\\
$e^c$ & $p_1\wedge p_2+p_2\wedge p_3+p_3\wedge p_1$ & all the $12$ angles & $1$ & sign\\
$Q$ & $c_a\wedge(p_b-p_c)$ & $8$ angles & $1/6$ & $C+C'$\\
 & $c_a\wedge(2p_a-p_b-p_c)$ & $8$ angles, one opposite pair & &\\
$d^c$ & $\partial$ (full graph without $c_a$) & $8$ triangles with a tail, $1$ quadrilateral & $1/3$ & $C$\\
$L$ & $\partial$ (full graph without $p_b-p_c$) & $12$ triangles with a tail & $-1/2$ & $W$\\\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\emph{The portraits. The indices $a,b,c$ are different. ``Without'' means the contraction. The sign is the representation of dimension one where an exchange is $-1$, and $C'$ is $C$ multiplied by the sign. The other state of $L$, with $2p_a-p_b-p_c$, has $8$ graphs.}}\label{tab:part}
\end{table}

\begin{figure}[ht]\centering
\begin{tikzpicture}[line join=round,line cap=round,>=stealth]
\draw[black!75,line width=1.3pt,solid] (0.875,1.516)--(-0.875,1.516);\draw[black!75,line width=1.3pt,densely dotted] (-0.875,1.516)--(0.000,0.000);\draw[black!75,line width=1.3pt,densely dashed] (0.000,0.000)--(0.875,1.516);\draw[->,red!75!black,line width=1.2pt] (-0.047,1.276) arc(100:420:.27);\draw[black!75,line width=1.3pt,solid] (-1.750,0.000)--(0.000,0.000);\draw[black!75,line width=1.3pt,densely dashed] (-0.875,1.516)--(-1.750,0.000);\draw[->,red!75!black,line width=1.2pt] (-0.922,0.771) arc(100:420:.27);\draw[black!75,line width=1.3pt,densely dotted] (1.750,0.000)--(0.875,1.516);\draw[black!75,line width=1.3pt,solid] (0.000,0.000)--(1.750,0.000);\draw[->,red!75!black,line width=1.2pt] (0.828,0.771) arc(100:420:.27);\draw[black!75,line width=1.3pt,densely dashed] (0.000,3.031)--(-0.875,1.516);\draw[black!75,line width=1.3pt,densely dotted] (0.875,1.516)--(0.000,3.031);\draw[->,red!75!black,line width=1.2pt] (-0.047,2.287) arc(100:420:.27);\shade[ball color=blue!75!black] (0.875,1.516) circle(.1);\shade[ball color=orange!90!black] (-1.750,0.000) circle(.1);\shade[ball color=red!80!black] (-0.875,1.516) circle(.1);\shade[ball color=orange!90!black] (1.750,0.000) circle(.1);\shade[ball color=green!50!black] (0.000,0.000) circle(.1);\shade[ball color=orange!90!black] (0.000,3.031) circle(.1);\node[font=\small] at (0,-.55) {$e^c$: twelve corners, one sense};
\draw[blue!70!black,line width=1.5pt] (2.975,1.782)--(4.325,1.782);\draw[blue!70!black,line width=1.5pt] (2.975,1.782)--(3.794,2.142);\draw[gray!45,line width=.4pt] (2.975,1.782)--(3.650,2.952);\draw[gray!45,line width=.4pt] (4.325,1.782)--(3.794,2.142);\draw[gray!45,line width=.4pt] (4.325,1.782)--(3.650,2.952);\draw[gray!45,line width=.4pt] (3.794,2.142)--(3.650,2.952);\fill[black!70] (2.975,1.782) circle(0.05);\fill[black!70] (4.325,1.782) circle(0.05);\fill[black!70] (3.794,2.142) circle(0.05);\fill[black!70] (3.650,2.952) circle(0.05);\node[font=\small] at (3.030,2.750) {$+$};\draw[gray!45,line width=.4pt] (4.725,1.782)--(6.075,1.782);\draw[gray!45,line width=.4pt] (4.725,1.782)--(5.544,2.142);\draw[gray!45,line width=.4pt] (4.725,1.782)--(5.400,2.952);\draw[gray!45,line width=.4pt] (6.075,1.782)--(5.544,2.142);\draw[blue!70!black,line width=1.5pt] (6.075,1.782)--(5.400,2.952);\draw[blue!70!black,line width=1.5pt] (5.544,2.142)--(5.400,2.952);\fill[black!70] (4.725,1.782) circle(0.05);\fill[black!70] (6.075,1.782) circle(0.05);\fill[black!70] (5.544,2.142) circle(0.05);\fill[black!70] (5.400,2.952) circle(0.05);\node[font=\small] at (4.780,2.750) {$+$};\draw[blue!70!black,line width=1.5pt] (2.975,0.132)--(4.325,0.132);\draw[gray!45,line width=.4pt] (2.975,0.132)--(3.794,0.492);\draw[gray!45,line width=.4pt] (2.975,0.132)--(3.650,1.302);\draw[gray!45,line width=.4pt] (4.325,0.132)--(3.794,0.492);\draw[blue!70!black,line width=1.5pt] (4.325,0.132)--(3.650,1.302);\draw[gray!45,line width=.4pt] (3.794,0.492)--(3.650,1.302);\fill[black!70] (2.975,0.132) circle(0.05);\fill[black!70] (4.325,0.132) circle(0.05);\fill[black!70] (3.794,0.492) circle(0.05);\fill[black!70] (3.650,1.302) circle(0.05);\node[font=\small] at (3.030,1.100) {$-$};\draw[gray!45,line width=.4pt] (4.725,0.132)--(6.075,0.132);\draw[blue!70!black,line width=1.5pt] (4.725,0.132)--(5.544,0.492);\draw[gray!45,line width=.4pt] (4.725,0.132)--(5.400,1.302);\draw[gray!45,line width=.4pt] (6.075,0.132)--(5.544,0.492);\draw[gray!45,line width=.4pt] (6.075,0.132)--(5.400,1.302);\draw[blue!70!black,line width=1.5pt] (5.544,0.492)--(5.400,1.302);\fill[black!70] (4.725,0.132) circle(0.05);\fill[black!70] (6.075,0.132) circle(0.05);\fill[black!70] (5.544,0.492) circle(0.05);\fill[black!70] (5.400,1.302) circle(0.05);\node[font=\small] at (4.780,1.100) {$-$};\node[font=\small] at (4.520,-.55) {$u^c$: four angles};
\draw[gray!65,line width=.6pt] (9.000,2.950)--(7.550,1.270);\draw[gray!65,line width=.6pt] (9.000,2.950)--(10.450,1.630);\draw[gray!65,line width=.6pt] (9.000,2.950)--(8.550,1.870);\draw[gray!65,line width=.6pt] (9.000,2.950)--(9.450,1.030);\draw[gray!65,line width=.6pt] (9.000,-0.050)--(7.550,1.270);\draw[gray!65,line width=.6pt] (9.000,-0.050)--(10.450,1.630);\draw[gray!65,line width=.6pt] (9.000,-0.050)--(8.550,1.870);\draw[gray!65,line width=.6pt] (9.000,-0.050)--(9.450,1.030);\draw[gray!65,line width=.6pt] (7.550,1.270)--(8.550,1.870);\draw[gray!65,line width=.6pt] (7.550,1.270)--(9.450,1.030);\draw[gray!65,line width=.6pt] (10.450,1.630)--(8.550,1.870);\draw[gray!65,line width=.6pt] (10.450,1.630)--(9.450,1.030);\draw[->,red!75!black,line width=1.4pt] (9.000,2.770) to[bend left=14] node[pos=.36,right=0pt,font=\small] {$2$} (9.000,0.120);\draw[->,blue!70!black,line width=1.1pt] (8.768,2.681)--(7.753,1.505);\draw[->,blue!70!black,line width=1.1pt] (9.232,2.739)--(10.247,1.815);\draw[->,blue!70!black,line width=1.1pt] (8.928,2.777)--(8.613,2.021);\draw[->,blue!70!black,line width=1.1pt] (9.072,2.643)--(9.387,1.299);\node[font=\small,text=blue!70!black] at (7.950,2.400) {$-\frac12$};\fill[red!75!black] (9.000,2.950) circle(.09);\fill[black!75] (9.000,-0.050) circle(.09);\fill[black!75] (7.550,1.270) circle(.09);\fill[black!75] (10.450,1.630) circle(.09);\fill[black!75] (8.550,1.870) circle(.09);\fill[black!75] (9.450,1.030) circle(.09);\node[font=\small] at (9.000,-.55) {$6Y$: how a link moves};\end{tikzpicture}
\caption{\emph{On the left, the four faces of the tetrahedron on a plane. The three styles are the three pairs of opposite edges. In each face the three corners are run in the same sense, and the sum of the twelve corners is the positron. In the middle, one component of an antiquark $u^c$. On the right, the six links as the vertices of an octahedron, and the jumps of one of them under $6Y$.}}\label{fig:part}
\end{figure}

The most beautiful portrait is the one of the positron. Each face of the tetrahedron contains one link of each pair, and seen from outside the three pairs are always in the same cyclic order, because the rotations permute the three pairs only cyclically. Hence $e^c$ is the sum of the twelve corners of the faces, each run in the same sense. A mirror inverts the sense, and $e^c$ changes sign. These portraits depend on the choice of a basis. The gauge transformations mix them, and only the whole spaces have a meaning.

How do the $24$ permutations act on the family? The trace of $g$ on all the graphs is $\det_U(1+g)=2\det_V(1+g)$, i.e., the count with signs of the graphs preserved by $g$, and by Corollary \ref{cor:real} the even cycles have a quarter of it. This is $16$ for the identity, $1$ for the permutations that turn three points, and zero for all the others. The family contains $1$, the sign and $W$ once, $C$ and $C'$ twice.

\section{Why four points, and what is missing}
\subsection{Two reasons for four} The first reason is economy. A solid with $E$ edges gives $E-1$ modes and $2^{E-2}$ even cycles. The tetrahedron has six edges, the cube and the octahedron twelve, the dodecahedron and the icosahedron thirty. The numbers of modes are $5$, $11$ and $29$, i.e., odd and at least five. By Corollary \ref{cor:anom} \emph{the anomalies do not select the tetrahedron}. But five is the smallest number that is allowed, and the next solids give $2^{10}=1024$ and $2^{28}$ components. The second reason is in the forces.

\begin{thm}[four points and the volume]\label{thm:four}
Let $n\geq3$, and let $V_n$ be the space of the functions on the pairs of $n$ points with zero sum. For each pair $l$ let $s_l$ be the exchange of its points, and $e^{itA_l}$ a shortest road of unitary maps of $V_n$ from the identity to $s_l$, with $0\leq t\leq\pi$, for the metric $\mathrm{tr}A^2$ of \cite{C30}. Suppose that the permutations carry the roads one into the other, i.e., $A_{gl}=gA_lg^{-1}$. Such roads can preserve the volume if and only if $n=4$.
\end{thm}
\begin{proof}
Let $l=\{x,y\}$. The space reversed by $s_l$ is made of the functions with $f\{x,z\}=-f\{y,z\}=r_z$, where $z$ is one of the other points, and zero on the other pairs. Its dimension is $n-2$. As in \cite[Thm.~7]{C30}, on a shortest road $A_l$ is zero on the space fixed by $s_l$ and has eigenvalues $\pm1$ on the reversed one. It commutes with the permutations that keep $l$. They permute the numbers $r_z$, and the exchange of $x$ and $y$ changes their sign. For $n\geq4$ there are two inequivalent irreducible parts, the constant $r$ and the $r$ with zero sum, of dimensions $1$ and $n-3$. Then $A_l$ is $\pm1$ on each of them, and its trace is $\pm1\pm(n-3)$. It is zero only for $n=4$. For $n=3$ the trace is $\pm1$. Conversely, for $n=4$ the opposite signs are allowed, and they are the roads of \cite{C30}.
\end{proof}

The hypotheses are strong. For each even $n$ there are longer symmetric roads that preserve the volume, where $A_l$ is $n-3$ on the first part and $-1$ on the second one. The first reason looks at the matter and wants five modes, i.e., six links. The second one looks at the forces and wants four points. \emph{Four points have six links.}

\subsection{Where the six links meet} In \cite{C23,C24,C30} matter carries the space $V$ at each point of the crystal. Is $V$ what a particle finds around itself? Let $\Lambda$ be the crystal, i.e., the vectors of $\ZZ^4$ with even sum.

\begin{prop}[a point sees three classes]\label{prop:where}
From a point of the crystal leave only three of the six classes of links, with eight links in each. The other three classes join its $24$ neighbours among themselves, with $32$ links in each. The motions that fix the point give only $6$ permutations of the kinds, and the operators on $V$ that commute with them form a space of dimension five, that contains also operators between $C$ and $W$.
\end{prop}
\begin{proof}
A link of $x$ joins the kind of $x$ with one of the other three, and there are eight neighbours of each other kind \cite{C23}. A neighbour is linked to four neighbours of each of the two kinds different from its own and from the one of $x$, and $8\cdot4=32$. A motion that fixes $x$ fixes its kind, and it can permute the other three. Under these permutations $C$ is the sum of the trivial representation and of the one of dimension two, that is also $W$. Hence the commutant has dimension $1+2^2=5$.
\end{proof}

In the action of \cite{C24} matter is on $\Lambda$, and the forces are on the \emph{half steps} $\pm e_i$. A half step goes from a point of $\Lambda$ to a \emph{station}, i.e., a vector of $\ZZ^4$ with odd sum. The stations form a second crystal $\Lambda+e_1$, equal to the first one, with its own four kinds.

\begin{prop}[each particle sits in a hole]\label{prop:hole}
Let $x\in\ZZ^4$, and let $x\pm e_i$ be the ends of its eight half steps.

\textup{(i)} They are the points nearest to $x$ of a crystal of which $x$ is a hole. The two ends of an axis have the same kind. Hence the four kinds are the four axes, and the six classes of links are the six coordinate planes, with four links in each. The rotations of the hypercube around $x$ give all the $24$ permutations of the kinds, and the operators on $V$ that commute with them are the numbers on $C$ and on $W$.

\textup{(ii)} So the functions with zero sum on the six planes through $x$ are a space $V_x$. We can identify it with a fixed $V$ in two ways, by the axes or by the kinds. They differ by a gauge transformation with values in $G$.

\textup{(iii)} The action of \cite{C24}, translated by the half step $e_1$, has matter on the stations and the forces on the same half steps. It has the same parameters, the same positivity under the reflection of the time $e_4$, and the same light modes.
\end{prop}
\begin{proof}
(i) The eight ends have the same parity, and $x$ has the other one, hence it is a hole of their crystal. The difference $2e_i$ has all the components even, so that the two ends of an axis have the same kind, and different axes have different kinds \cite[Thm.~1]{C23}. Two ends on different axes are linked, and a plane contains four such pairs. The rotations of the hypercube permute the axes in all the ways. The spaces $C$ and $W$ are irreducible and inequivalent for the $24$ permutations.

(ii) If we move $x$ by a vector $r$ of $\Lambda$, the kind of the end on each axis changes by the class of $r$. This is a sum in the field of \cite{C30}, i.e., the identity or a double exchange. On $V$ a double exchange is $\mathrm{diag}(1,-1,-1)$ on $C$, in a suitable basis, and the identity on $W$, and it belongs to $G$. It depends only on $x$, as a gauge transformation does. The two parities are treated separately.

(iii) The gauge field is on all the half steps of $\ZZ^4$, and its action is a sum on all the plaquettes. Hence it is invariant under all the integer translations. The other terms are carried by the translation from $\Lambda$ to $\Lambda+e_1$. The translation is in space, so that it commutes with the reflection of $e_4$ and it is a change of variables in the integral.
\end{proof}

Therefore \emph{at a point the space $V$ is a hypothesis, and at a hole it is geometry}. We can put matter on the holes of $\Lambda$, or we can leave it where it is and look at the crystal of the stations. It is the same action with other names. The walls are in the fifth direction and they do not move. The masses, the Yukawa terms, the Higgs field and $\phi$ move with the matter. The forces remain on the half steps, and we look at them from the other end. The names that change are the ones of the four kinds, because now there are two tetrahedra. The kinds of the sites of matter give the waves, i.e., the families. The kinds of the stations around a site give $V$, i.e., the charges. This agrees with \cite[Thm.~12]{C23}, where the two permutations of three objects are different.

The gain is a place for $V$, and not a dynamics. We do not know why a particle must carry the functions on the planes around it. The rule of the links, the exterior algebra and the zero boundary are still assumed.

\subsection{Is there a fermion on each link?} The operators $a_l^\dagger$ satisfy the rules of the fermions. Could a hole be a small box, with a place for a fermion on each of its six planes, and the $64$ graphs be the states of the box? There are two obstacles. The even states of a box of fermions are bosons, while in our construction the spin and the anticommuting variables are put by hand. Moreover the box contains all the $64$ graphs, and the zero boundary has to be imposed. If we keep the sixth mode, and all the even graphs are left-handed, we find one family and its mirror. This is the content of the two walls of \cite{C24,C33}, with $u$ absent on one wall and present on the other, but we have no derivation of this correspondence.

Could the spin be a form too? In the theory of K\"ahler and Dirac the fermions are forms on the space-time, with $2^4=16$ components, that are four copies of a Dirac fermion \cite{BJ,BCPT}. The identification of the copies with the families \cite{BDH} is excluded, because there is not a fourth family of the same type \cite{BCPT}. We could take the subsets of the four axes through a hole for the spin, and of the six planes for the charges. But we find again four copies, and nothing ties the parity of the planes to the handedness of the spin. In the work of Krasnov \cite{Kr} the spin and the charges are together, for one family, and the solid does not appear.

\section{The accounts}
\begin{table}[ht]\centering\small
\begin{tabular}{lp{11.2cm}}\toprule
proved & a family as even cycles, and the mass as a complement (Thm.~\ref{thm:cyc}); the chirality as a determinant (Thm.~\ref{thm:chir}), with the connected links, the permutations and the Higgs field; the odd sums and the smallest number of modes (Thm.~\ref{thm:mom}, Cor.~\ref{cor:anom}); \textbf{chirality and the absence of anomalies exclude the arrow and fix the volume} (Cor.~\ref{cor:road}); the hypercharge as a jump (Thm.~\ref{thm:hop}); the portraits; four points and the volume (Thm.~\ref{thm:four}); \textbf{the space $V$ as the geometry of a hole} (Prop.~\ref{prop:where}, \ref{prop:hole})\\[2pt]
known & the family as an exterior algebra and the binary code \cite{GG,BH}; the spinors of $SO(2n)$, the difference of their characters, their anomalies, and the two types of spinors in equal number in a larger group \cite{FH,MS,WZ,GGa}; the coupling \eqref{yuk}; the forms as fermions \cite{BJ,BDH,BCPT}\\[2pt]
from other works & the four kinds and the circles of the links \cite{C23}; the space $V$, the shortest roads with and without arrow, and $6Y=D-\frac12E$ \cite{C30}; the action \cite{C24}\\[2pt]
assumed & matter carries $V$; a link can be travelled by the shortest road, and the tetrahedron respects the circles; the gauge principle; \textbf{matter is chiral and has no anomaly}; for Theorem \ref{thm:four}, no arrow; \textbf{matter has values in the exterior algebra of the links; the boundary is zero; the even cycles are left-handed}; the fields are fermions with spin; the Higgs field is in $W$\\[2pt]
open & a reason for the exterior algebra and for the zero boundary; the number of the families; the masses; why matter feels the planes around it; a role for the constant mode in the action of \cite{C24}\\\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\emph{The accounts of this work.}}\label{tab:led}
\end{table}

The accounts are in Table \ref{tab:led}. We did not derive one family from the tetrahedron. We changed the question. Instead of a list of six fields with their charges we have to explain a single sentence, i.e., \emph{matter is made of the even combinations of links without boundary}. The graphs give to the known sentence a picture and not a reason. In \cite{C22} the group is given, and the family is the smallest matter without masses and anomalies on which it acts faithfully. Here the exterior algebra is given, and chirality and the anomalies choose the group among the ones that the shortest roads can make. There is no new prediction. The neutral field $\nu^c$ is necessary here, because the empty graph is an even cycle.

\section{Conclusions and future developments}
We asked what the $64$ maps of a village with four houses have to do with matter. The maps with an even number of roads contain a family and its mirror image. Without boundary one family remains, and with the mirror a neutral mode disappears. The same principle, i.e., a neutral mode makes left and right equal, explains why the permutations of the solid do not see the handedness, why the forces see it only if the links connect the four points, why the road of a link has no arrow, and why the Higgs field can give the masses.

We find it beautiful that so many facts are contained in the determinant $\det(1-g)$ of five modes, and that a particle, if we look at the stations around it, sits in the middle of the tetrahedron of its own charges. It would be definitely interesting to know why nature should impose the zero boundary.

We see three directions for a future work. The first one is the action of \cite{C24} with all the six modes, where the constant mode is related to the second wall, so that the condition on the boundary becomes the choice of a wall. The second one is to see if the graphs prefer some of the four coefficients of the couplings of the Higgs field. The third one is the number three. The three pairs of opposite links are colours in the graphs, and in \cite{C23} they are also the names of the families. A reason for having both is missing.

\subsection*{Reproducibility} The script \texttt{edges\_v2.py} verifies numerically the main statements, i.e., the cycles, the charges, the masses, the determinant, the $64$ sets of links, the odd sums, the roads of Corollary \ref{cor:road} in all the cases and the ones for $n$ from $3$ to $9$, the jumps, the portraits, and the links and the permutations around a point and around a hole.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\end{document}